\documentclass[11pt]{article}

\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The two largest induced even-cycle counts in planar graphs},
  pdfauthor={Yiheng Fang}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\title{The two largest induced even-cycle counts\\ in planar graphs}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Fix \(k\ge 4\) and let \(a_1\le\cdots\le a_k\) be positive integers
summing to \(n-k\) and differing by at most one. For all sufficiently
large \(n\), the two largest distinct numbers of induced \(2k\)-cycles
in an \(n\)-vertex planar graph are \(M=\prod_{i=1}^k a_i\) and
\(M-\prod_{i=1}^{k-2}a_i\). The maximizers are precisely the graphs
obtained by blowing up alternate vertices of a \(2k\)-cycle to classes
of sizes \(a_1,\ldots,a_k\) in any order and adding an arbitrary linear
forest within each class. This proves the even case of a conjecture of
Savery for lengths at least eight. One edge between two consecutive
largest classes suffices to attain the second value. For each fixed
\(0<c<k^{1-k}\), every \(n\)-vertex planar graph with at least \(M-cn^{k-1}\)
such cycles has a cyclically ordered independent set of \(k\) vertices
in which every remaining vertex has exactly two consecutive neighbors,
provided \(n\) is sufficiently large. The constant \(k^{1-k}\) is sharp.
\end{abstract}

\section{Introduction}

How many induced cycles of a given length can a planar graph contain?
For even lengths, a natural construction starts with a cycle and
replaces alternate vertices by large independent sets. Each choice of
one vertex from each set gives an induced cycle. Balancing the sizes
maximizes the number of such choices, and adding edges within the sets
leaves all these cycles intact. An edge between two sets destroys
every cycle obtained by choosing both endpoints. When several such
edges are present, new induced cycles may compensate for some of this
loss. We show that the minimum loss from adding a single edge between
sets in the balanced construction is exactly the gap between the two
largest induced cycle counts.

All graphs are finite and simple. We fix \(k\ge 4\) and write \(I(G)\)
for the number of sets of vertices of \(G\) inducing a copy of \(C_{2k}\).
For \(n\ge 2k\), define \(a_1\le\cdots\le a_k\) by
\[
  a_i\in\mathbb Z_{>0},\qquad \sum_{i=1}^k a_i=n-k,\qquad
  a_k-a_1\le 1.
\]
Write
\[
  M=\prod_{i=1}^k a_i,\qquad D=\prod_{i=1}^{k-2}a_i .
\]
We call a list of \(k\) positive integers \emph{balanced} if its
entries differ by at most one. Indices on cyclically ordered vertices
and classes are read modulo \(k\).

An \emph{alternating blow-up} of \(C_{2k}\) has \(k\) independent
vertices \(h_1,\ldots,h_k\), called \emph{hubs}, and \(k\) disjoint
nonempty independent sets \(B_1,\ldots,B_k\) partitioning the remaining
vertices. Each vertex of \(B_i\) is adjacent to \(h_i\) and \(h_{i+1}\),
and these are all the edges. A \emph{linear forest} is a disjoint
union of paths, allowing isolated vertices.

\begin{theorem}\label{thm:gap}
For every fixed \(k\ge 4\) and all sufficiently large \(n\), the two
largest distinct values of \(I(G)\) over planar graphs \(G\) of order
\(n\) are
\[
                         M \quad\text{and}\quad M-D.
\]
The graphs attaining \(M\) are exactly the alternating blow-ups with
class sizes \(a_1,\ldots,a_k\) in any cyclic order, augmented by an
arbitrary linear forest within each class.

To attain \(M-D\), take a balanced alternating blow-up with classes
of sizes \(a_{k-1}\) and \(a_k\) consecutive. In the embedding described
in Section~\ref{sec:construction}, join the two vertices of these
classes on the boundary of the central face by a single edge.
\end{theorem}

Savery~\cite[Conjecture~3]{Savery45} proposed the balanced construction
for the maximum number of induced cycles of each length at least six.
He proved the conjecture for length six and classified all maximizers
in that case~\cite[Theorem~3]{Savery6}. Theorem~\ref{thm:gap} settles
the remaining even lengths. Throughout, the numbering of results in
cited works refers to the arXiv versions listed in the bibliography.

We also obtain a structural conclusion for graphs whose deficit from
\(M\) can be an order of magnitude larger than \(D\). For any cyclically
ordered independent set \(H=\{h_1,\ldots,h_k\}\) in \(G\), define
\begin{equation}\label{eq:classes}
 B_i=\{v\in V(G)\setminus H:
       N_G(v)\cap H=\{h_i,h_{i+1}\}\},\qquad b_i=|B_i|,
\end{equation}
where \(N_G(v)\) is the open neighborhood of \(v\). Put
\[
 S=V(G)\setminus\Bigl(H\cup\bigcup_{i=1}^k B_i\Bigr),
 \qquad s=|S|.
\]
We call the vertices of \(S\) exceptional. The classes in
\eqref{eq:classes} contain \emph{all} vertices with the indicated
hub neighborhoods.

\begin{theorem}[Sharp stability]\label{thm:stability}
Fix \(k\ge 4\) and \(0<c<k^{1-k}\). For all sufficiently large
\(n\) depending on \(k\) and \(c\), every planar graph \(G\) of order
\(n\) with
\[
                         I(G)\ge M-cn^{k-1}
\]
has a cyclically ordered independent set \(H\) of \(k\) hubs such that
\[
            S=\varnothing,\qquad
            b_i=\frac{n-k}{k}+O_k(\sqrt n)\quad(1\le i\le k).
\]
Edges between distinct classes are allowed. The conclusion fails
for \(c=k^{1-k}\).
\end{theorem}

\subsection*{Background and proof strategy}

For ordinary cycles, Cox and Martin~\cite[Lemma~2.5]{CoxMartin}
reduced the asymptotic upper bound for \(C_{2k}\) to an optimization
problem for weighted \(k\)-cycles. Lv, Gy\H{o}ri, He, Salia, Tompkins
and Zhu~\cite[Theorems~1 and~2]{LvEtAl} solved that problem and proved
that the maximum number of ordinary \(2k\)-cycles in a planar graph
of order \(n\) is \((k^{-k}+o(1))n^k\). The balanced construction
therefore gives the correct leading term also for induced cycles.

Lou, Song, Yan and Zhou~\cite[Lemma~3.7 and Theorem~3.8]{LouEtAl}
proved stability for the weighted problem and obtained a decomposition
of planar graphs with nearly the maximum number of ordinary
\(2k\)-cycles. They used this structure to determine the exact maximum
for ordinary cycles in triangle-free planar graphs. Their analysis of
cycles through the remaining vertices~\cite[Section~4]{LouEtAl}
is particularly relevant here. We give a self-contained derivation of
the structure we need, following the path argument of~\cite{LvEtAl}
and using a truncation by partial derivatives for weighted stability.
Inducedness forces the hubs to be independent.

Call the set of all hubs together with one vertex from each class a
\emph{transversal}. The key estimate is for the number \(R\) of
induced \(2k\)-cycles whose vertex sets are not transversals. Once
\(s=o(n)\), we prove in Proposition~\ref{prop:count} that
\[
 R=O_k\bigl(n^{k-2}(s+1)^2\bigr),\qquad
 R=O_k(n^{k-3})\quad\text{if }s=0.
\]
Indeed, a class vertex on an induced cycle containing both its hubs
must occur between them. We bound how often this can happen and show
that every other vertex on the cycle lies in a fixed set of size
\(O_k(s+1)\). Counting alternate edges of the cycle then gives the
estimates. The first is small compared with the loss of order
\(s n^{k-1}\) from \(s\ge 1\) exceptional vertices. The second is
small compared with the loss of order \(n^{k-2}\) from a single edge
between classes. When there is at most one such edge and \(s=0\),
we obtain the exact count directly.

\section{Transversals and the two constructions}\label{sec:construction}

Suppose \(H\) is an independent set of hubs with nonempty classes as
in~\eqref{eq:classes}. Call an edge joining distinct classes an
\emph{interclass edge}. The prescribed incidences with the hubs give a
cycle on every transversal. Thus a transversal induces a \(2k\)-cycle
if and only if it contains no interclass edge.

\begin{lemma}\label{lem:one}
Suppose \(S=\varnothing\), each \(G[B_i]\) is a forest, and \(G\)
has at most one interclass edge. Then every induced \(2k\)-cycle is
a transversal. In particular, writing \(P=\prod_{i=1}^k b_i\), we have
\(I(G)=P\) if there is no interclass edge, and
\[
        I(G)=P-\prod_{\ell\notin\{i,j\}} b_\ell
\]
if the unique interclass edge joins \(B_i\) to \(B_j\).
\end{lemma}

\begin{proof}
Let \(Q\) be an induced \(2k\)-cycle. If \(Q\) uses an edge of
\(G[B_i]\), it omits both \(h_i\) and \(h_{i+1}\), since either hub
would form a triangle with the ends of the edge. The forest \(G[B_i]\)
cannot contain \(Q\). Entering and leaving \(B_i\) would therefore
require two distinct interclass edges.

It follows that every edge of \(Q\) between nonhubs is an interclass
edge. The number of edges of \(Q\) incident with hubs is twice the
number of hubs on \(Q\), by independence. As \(Q\) has even length,
it uses an even number of interclass edges and hence none. It
alternates between hubs and nonhubs and uses all \(k\) hubs.
Two vertices of the same class would induce a \(4\)-cycle with their
two hubs, impossible in \(Q\). Thus \(Q\) is a transversal. A single
interclass edge excludes exactly the transversals containing both
its endpoints, giving the formula.
\end{proof}

To draw the graphs in Theorem~\ref{thm:gap}, place the hubs at the
corners of a regular \(k\)-gon in cyclic order. For each side
\(h_i h_{i+1}\), place the vertices of \(B_i\) along the outward
perpendicular ray from its midpoint, with the first vertex at the
midpoint. Order the components of the prescribed linear forest
consecutively, each in path order. Join every class vertex to the two
ends of its side by straight segments. For a fixed side the resulting
two-edge paths are nested. Every point of these paths other than the
hubs has its unique nearest point on the closed polygon in the
relative interior of that side. Thus paths belonging to different
sides meet only at shared hubs.

Consecutive paths for the same side bound an empty quadrilateral.
Each prescribed forest edge can be drawn along the ray in the
corresponding quadrilateral. This gives a plane drawing for every
choice of linear forests. For balanced sizes, Lemma~\ref{lem:one}
gives \(I(G)=M\).

Now take the classes independent and put sizes \(a_{k-1}\) and \(a_k\)
on consecutive sides. The vertices at the two midpoints lie on the
inward-facing paths bounding the central face. Join them by a segment
in that face, as in Figure~\ref{fig:gap}. By Lemma~\ref{lem:one}
the count decreases by precisely \(D\).

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(146,142)(-12,-17)
  \thinlines
  \put(28,28){\line(1,0){60}}
  \put(28,28){\line(3,-1){30}}
  \put(28,28){\line(3,-2){30}}
  \put(28,28){\line(1,-1){30}}
  \put(88,28){\line(-3,-1){30}}
  \put(88,28){\line(-3,-2){30}}
  \put(88,28){\line(-1,-1){30}}
  \put(88,28){\line(0,1){60}}
  \put(88,28){\line(1,3){10}}
  \put(88,28){\line(2,3){20}}
  \put(88,28){\line(1,1){30}}
  \put(88,88){\line(1,-3){10}}
  \put(88,88){\line(2,-3){20}}
  \put(88,88){\line(1,-1){30}}
  \put(28,88){\line(1,0){60}}
  \put(28,88){\line(3,1){30}}
  \put(28,88){\line(3,2){30}}
  \put(88,88){\line(-3,1){30}}
  \put(88,88){\line(-3,2){30}}
  \put(28,28){\line(0,1){60}}
  \put(28,28){\line(-1,3){10}}
  \put(28,28){\line(-2,3){20}}
  \put(28,88){\line(-1,-3){10}}
  \put(28,88){\line(-2,-3){20}}
  \multiput(61,31)(3,3){9}{\circle*{1.5}}
  \multiput(58,28)(0,-10){4}{\circle*{4}}
  \multiput(88,58)(10,0){4}{\circle*{4}}
  \multiput(58,88)(0,10){3}{\circle*{4}}
  \multiput(28,58)(-10,0){3}{\circle*{4}}
  \multiput(28,28)(60,0){2}{\circle*{6}}
  \multiput(28,88)(60,0){2}{\circle*{6}}
  \put(23,23){\makebox(0,0)[tr]{\small \(h_1\)}}
  \put(93,23){\makebox(0,0)[tl]{\small \(h_2\)}}
  \put(93,93){\makebox(0,0)[bl]{\small \(h_3\)}}
  \put(23,93){\makebox(0,0)[br]{\small \(h_4\)}}
  \put(58,-11){\makebox(0,0){\small \(B_1\)}}
  \put(129,58){\makebox(0,0){\small \(B_2\)}}
  \put(58,118){\makebox(0,0){\small \(B_3\)}}
  \put(-3,58){\makebox(0,0){\small \(B_4\)}}
\end{picture}
\caption{For \(k=4\) and class sizes \(4,4,3,3\), the dotted edge
excludes \(3\cdot 3=9\) of the \(144\) transversals. The resulting
graph has exactly \(135\) induced \(8\)-cycles.}
\label{fig:gap}
\end{figure}

\section{Weighted cycles}\label{sec:weighted}

Let \(w\) assign nonnegative weights to the edges of a finite complete
graph, with zero weights allowed to represent absent edges. Its
\emph{mass} is \(\sum_e w_e\). Define
\[
 F(w)=\sum_{C\cong C_k}\prod_{e\in E(C)}w_e,\qquad
 L_e(w)=\sum_{\substack{C\cong C_k\\e\in E(C)}}
                      \prod_{f\in E(C)\setminus\{e\}}w_f .
\]
Here the cycles are ordinary cycles counted once by edge set. For
\(e=xy\), the derivative \(L_e=\partial F/\partial w_e\) is the
sum of weight products over simple paths of length \(k-1\) from
\(x\) to \(y\). Put \(A=k^{-k}\).

\begin{lemma}[Weighted cycles]\label{lem:weights}
For weights of mass at most one, \(F(w)\le A\), with equality if and
only if the positive edges form a \(k\)-cycle with each weight \(1/k\).
Moreover, along any sequence of such weightings with \(F(w)\to A\),
there is, for each sufficiently late term, a \(k\)-cycle whose edge
weights are all \(1/k+o(1)\) and outside which the total mass is \(o(1)\).
\end{lemma}

The extremal statement is due to Lv et al.~\cite{LvEtAl} and the
stability statement for mass one to Lou et al.~\cite{LouEtAl}.
We include the proof to make explicit how stability can be obtained
by retaining a bounded number of edges.

\begin{proof}
\emph{A path estimate.}
For a weighting of mass \(T\), the sum of products along simple paths
of length \(\ell\ge 1\) starting at a fixed vertex \(x\) is at most
\((T/\ell)^\ell\). For \(\ell=1\) the sum is the weighted degree
\(d\) of \(x\). For \(\ell\ge 2\), delete \(x\) after the first step.
The remaining mass is \(T-d\), so induction and the
arithmetic--geometric mean inequality give the bound
\begin{equation}\label{eq:path}
 d\left(\frac{T-d}{\ell-1}\right)^{\ell-1}
 \le \left(\frac{T}{\ell}\right)^\ell .
\end{equation}

The same bound holds if the terminal vertex \(y\ne x\) is prescribed.
In this version, equality for \(T>0\) forces the positive edges to
form a single \(x\)-\(y\) path, all with weight \(T/\ell\). This
is immediate for \(\ell=1\). For \(\ell\ge 2\), attaining the bound
requires \(d=T/\ell\) by~\eqref{eq:path}. It also requires equality
in the continuation bound for each positive first edge \(xz\).
In particular \(z\ne y\), since a simple path
cannot reach \(y\) early. By induction the positive edges after
deleting \(x\) form a path with ends \(z\) and \(y\), all of weight
\(T/\ell\). This determines \(z\) uniquely, so \(xz\) has weight \(d\).

\emph{The maximum.}
Fix a vertex set of size at least \(k\) and maximize \(F\) on the
compact simplex of mass one. A uniform \(k\)-cycle gives \(F=A\).
At a maximizer all positive edges have a common derivative \(\mu\),
since one can transfer a small amount of mass in either direction
between any two of them. As \(\sum_e w_eL_e=kF\), we have
\(\mu=kF\). For each positive edge \(e\), its contribution
\(w_e\mu\) is at most \(F\), so the maximum weight \(m\) is at most
\(1/k\).

Delete an edge \(x_1y\) of weight \(m\) to obtain the weighted graph
\(G_1\). Write \(P_i\) for the sum of products along simple paths
of length \(k-i\) from \(x_i\) to \(y\) in \(G_i\). Thus \(P_1=\mu\).
For \(1\le i\le k-2\), let \(d_i\) be the weighted degree of \(x_i\)
in \(G_i\), set \(G_{i+1}=G_i-x_i\), and choose \(x_{i+1}\ne y\)
in \(G_{i+1}\) maximizing the continuation sum \(P_{i+1}\).
Expanding by the first edge gives
\[
       P_i\le d_i P_{i+1}\quad(1\le i\le k-2),\qquad P_{k-1}\le m.
\]
Set \(S_t=\sum_{i=1}^t d_i\), so \(G_{t+1}\) has mass \(1-m-S_t\).

If \(S_{k-2}\le (k-2)/k\), then
\begin{equation}\label{eq:small}
 kF=P_1\le m\prod_{i=1}^{k-2}d_i
          \le m k^{-(k-2)}\le k^{-(k-1)} .
\end{equation}
Otherwise, let \(t\) be the first index with \(S_t>t/k\).
Then \(\prod_{i<t}d_i\le k^{-(t-1)}\), where an empty product is one.
From each path counted in \(P_t\), remove the first edge and reverse
the remaining path. The result is a path in \(G_{t+1}\) starting at
\(y\), and its last vertex determines the removed edge back to \(x_t\).
That edge has weight at most \(m\). The path estimate and the
arithmetic--geometric mean inequality give
\[
 P_t\le m\left(\frac{1-m-S_t}{k-t-1}\right)^{k-t-1}
     \le \left(\frac{1-S_t}{k-t}\right)^{k-t}
     < k^{-(k-t)} .
\]
Consequently \(kF=P_1<k^{-(k-1)}\), contradicting \(F\ge A\).

We therefore have equality in~\eqref{eq:small}, so \(F=A\) and
\(m=1/k\). Now \(P_1=k^{-(k-1)}\) attains the fixed-terminal path
bound for mass \(1-1/k\) and length \(k-1\). Restoring \(x_1y\)
to the resulting path gives the uniform cycle. By homogeneity,
\begin{equation}\label{eq:mass}
                     F(w)\le A\Bigl(\sum_e w_e\Bigr)^k ,
\end{equation}
also valid for zero mass or fewer than \(k\) vertices. This proves
the extremal statement.

\emph{Stability.}
For mass at most one,
\begin{equation}\label{eq:derivatives}
  \sum_e L_e(w)
  \le \sum_{\substack{J\subseteq E\\ |J|=k-1}}\prod_{f\in J}w_f
  \le \frac{1}{(k-1)!},
\end{equation}
where \(E\) is the edge set of the complete graph. Indeed, the edge
set of a path determines its closing edge uniquely, and each set of
\(k-1\) distinct edges occurs in \((k-1)!\) orders in the expansion
of \((\sum_e w_e)^{k-1}\).

Retain just the edges with \(L_e(w)\ge A/2\), setting the other
weights to zero to obtain \(w'\). By~\eqref{eq:derivatives} there are
at most \(2/(A(k-1)!)\) retained edges. Let \(b\) be the discarded
mass. Every lost cycle uses at least one discarded edge, so
by~\eqref{eq:mass},
\begin{align*}
 F(w)&\le F(w')+\sum_{e\ \mathrm{discarded}}w_e L_e(w)\\
     &\le A(1-b)^k+(A/2)b
      \le A-(A/2)b .
\end{align*}
If \(F(w)\to A\), then \(b=o(1)\) and \(F(w')\to A\).
Relabel the endpoints of retained edges and pad with zero weights
to put all the \(w'\) on one fixed finite vertex set. By continuity
and the equality case, every subsequential limit is a uniform
\(k\)-cycle. Compactness now implies that the \(\ell^1\)-distance
to the finite set of such weightings tends to zero. Each edge of a
closest cycle eventually has positive weight in \(w'\), so this
cycle also exists on the original vertex set. Restoring the discarded
mass proves the assertion.
\end{proof}

\section{Locating the hubs}\label{sec:hubs}

We use the planar edge bounds \(3v-6\) for simple graphs and \(2v-4\)
for simple bipartite graphs on \(v\ge 3\) vertices. Both follow from
Euler's formula by connecting components with bridges and counting
face boundary lengths, which are at least three and four, respectively.
In the bipartite case one may interchange the two parts of a component
before adding a bridge. In particular, a planar graph contains no
\(K_{3,3}\), so three distinct vertices have at most two common neighbors.

\begin{lemma}\label{lem:hubs}
Along any sequence of planar graphs of orders \(n\to\infty\) with
\(I(G)\ge (A-o(1))n^k\), there is, for every sufficiently late term,
a cyclically ordered independent set \(H\) of \(k\) hubs such that
the classes in~\eqref{eq:classes} satisfy
\[
                 b_i=n/k+o(n)\quad(1\le i\le k),\qquad s=o(n).
\]
\end{lemma}

\begin{proof}
Repeatedly remove a vertex of degree at most five, which exists at
each step by the planar edge bound. Orient each edge from the earlier
to the later endpoint in this order. The orientation is acyclic with
maximum outdegree at most five.

On an oriented cycle a source has both cycle edges outgoing and a
sink has both incoming. Fix an orientation pattern on \(2k\) labeled
cycle positions. If it occurs and has \(j\) sources, it has at most
\(n^j5^{2k-j}\) realizations. Choose the sources first, then process
the remaining positions in a topological order, using one previously
chosen in-neighbor for each. Sources are pairwise nonconsecutive, so
\(j\le k\), with equality only if sources and sinks alternate. As
there are boundedly many patterns for fixed \(k\), the cycles with
fewer than \(k\) sources contribute \(O_k(n^{k-1})\).

Put \(U=\{v:\deg_G(v)\ge n^{3/4}\}\). The degree sum gives
\(|U|\le 6n^{1/4}\). Among alternating patterns, the number of choices
for a specified sink outside \(U\) and its two neighboring sources
is at most
\[
             \sum_{v\notin U}\deg_G(v)^2\le 6n^{7/4}.
\]
The remaining \(k-2\) sources have at most \(n^{k-2}\) choices and
the remaining sinks at most five choices each. Thus all but
\(O_k(n^{k-1/4})\) realizations have all sinks in \(U\).

Under this condition each source has at least two neighbors in \(U\).
At most \(2\binom{|U|}{3}\) vertices have three or more, by exclusion
of \(K_{3,3}\). Hence a source that is in \(U\) or has more than two
neighbors there belongs to a set of size \(O(n^{3/4})\). Choosing
such a source, the other \(k-1\) sources and then the sinks costs
another \(O_k(n^{k-1/4})\) realizations.

Assign to each pair \(uv\) in \(U\) the weight
\[
 w_{uv}=\frac{1}{n}\bigl|\{x\notin U:N_G(x)\cap U=\{u,v\}\}\bigr| .
\]
The sets counted here are disjoint, so the mass is at most one.
Each remaining cycle specifies an ordinary \(k\)-cycle on \(U\) in
the order of its sinks, together with a choice of one source for
each successive pair. The unordered edge set of the sink cycle and
these choices determine the original cycle. Thus, counting copies
without labels, we obtain
\begin{equation}\label{eq:reduction}
                 I(G)\le n^k F(w)+O_k(n^{k-1/4}).
\end{equation}

By~\eqref{eq:reduction}, Lemma~\ref{lem:weights} and the hypothesis,
\(F(w)\to A\).
Choose a cycle \(h_1\cdots h_k h_1\) in the weighted graph whose
weights are all \(1/k+o(1)\). Its own product tends to \(A\), so all
other sink cycles together contribute \(o(1)\) to \(F(w)\). If two
of these \(k\) hubs are adjacent in \(G\), their edge is a chord
in every alternating realization with these sinks. Along any
subsequence with such an edge we would have \(I(G)=o(n^k)\), a
contradiction. Thus \(H\) is eventually independent. The vertices
counted by \(n w_{h_i h_{i+1}}\) belong to \(B_i\). These lower
bounds and the disjointness of the classes give the result.
\end{proof}

\section{Induced cycles outside the transversals}\label{sec:count}

Throughout this section, \(G\) is planar and \(H\) is a cyclically
ordered independent set of \(k\) hubs with all the classes
in~\eqref{eq:classes} nonempty. We impose no size condition on \(S\).

\begin{lemma}\label{lem:forest}
Each \(G[B_i]\) is a linear forest. At most two vertices of \(B_i\)
are incident with interclass edges.
\end{lemma}

\begin{proof}
Fix \(i\) and put \(u=h_i\), \(v=h_{i+1}\). Every vertex other than
\(u,v\) has at most two neighbors in \(B_i\), since three such
neighbors would give a \(K_{3,3}\) with that vertex and \(u,v\).
In particular, \(G[B_i]\) has maximum degree at most two.

Suppose \(B_i\) contains a cycle of length \(p\). This cycle and
the edges from its vertices to \(u,v\) give \(3p\) edges. Going
around the other way in the cyclic order, using one vertex of each
other class, gives a \(u\)-\(v\) path avoiding \(B_i\). Keep only
these edges and this path, and contract the path to a single edge.
The resulting simple planar graph has \(p+2\) vertices and \(3p+1\)
edges, contradicting the planar edge bound. Thus \(G[B_i]\) is a
linear forest.

The set
\[
        W_i=(H\setminus\{u,v\})\cup\bigcup_{j\ne i}B_j
\]
induces a connected graph. Indeed, the surviving hubs are linked in
path order by the intervening nonempty classes, and each vertex of
the other classes has at least one surviving hub neighbor. Contract
\(W_i\) to a vertex \(w\), discarding loops and parallel edges. Every
vertex of \(B_i\) incident with an interclass edge is now a common
neighbor of \(u,v,w\). Planarity is preserved by contraction, so
there are at most two such vertices.
\end{proof}

\begin{proposition}\label{prop:count}
Let \(R\) denote the number of induced \(2k\)-cycles in \(G\) whose
vertex sets are not transversals. Then
\[
                   R=O_k\bigl(n^{k-2}(s+1)^2\bigr).
\]
If \(s=0\), then \(R=O_k(n^{k-3})\). If also there is at most one
interclass edge, then \(R=0\).
\end{proposition}

\begin{proof}
Fix a cycle \(Q\) counted by \(R\). Call a vertex of \(B_i\) on
\(Q\) a \emph{connector} if both \(h_i\) and \(h_{i+1}\) lie on \(Q\).
By inducedness they must then be its two neighbors on \(Q\). Write
\(r\) for the number of connectors.

\emph{Bounding the number of connectors.}
Two connectors from the same class would give a \(4\)-cycle with
their hubs inside \(G[V(Q)]\), which is impossible. Each connector
therefore represents a distinct edge of the abstract cycle with
cyclic order \(h_1,\ldots,h_k\). If \(r=k\), then \(Q\) is a
transversal. If \(r=k-1\), the represented edges form a spanning
path. Subdividing each of them by its connector yields a path on
\(2k-1\) vertices along \(Q\). The last vertex joins its ends and,
by inducedness, has no other hub neighbors. Since all hubs are
present, \eqref{eq:classes} puts this vertex in the missing class,
again giving a transversal. Hence
\begin{equation}\label{eq:r}
                              r\le k-2.
\end{equation}

Suppose now that \(s=0\), and let \(h=|H\cap V(Q)|\). If \(h=k\),
all \(k\) nonhubs on \(Q\) are connectors, which we have excluded.
If \(h=k-1\), each of the \(k+1\) nonhubs on \(Q\) has at least
one of its two hubs present. Each such incidence is a cycle edge.
Counting the edges of \(Q\) incident with hubs, we get
\[
                       2(k-1)=k+1+r,
\]
so \(r=k-3\). If \(h\le k-2\) and \(r>0\), the represented edges
form a nonempty proper subgraph of the abstract cycle. This forest
uses at least \(r+1\) hubs, giving \(r\le h-1\le k-3\).
Including the case \(r=0\), we have proved
\begin{equation}\label{eq:r-sharp}
                          r\le k-3\qquad(s=0).
\end{equation}

\emph{Locating the other vertices.}
In each \(B_i\), mark every vertex adjacent to \(S\) or incident with
an interclass edge. Each vertex of \(S\) has at most two neighbors
in \(B_i\), as in Lemma~\ref{lem:forest}. By that lemma there are at
most \(2s+2\) marks in \(B_i\). Let \(X\) consist of \(H\cup S\)
and all class vertices at distance at most \(2k\) from a mark in
their own class forest. A ball of radius \(2k\) in a path has at
most \(4k+1\) vertices, whence
\[
                |X|\le k+s+k(2s+2)(4k+1)=O_k(s+1).
\]

Every vertex of \(Q\) other than a connector lies in \(X\). To see
this, take a nonconnector \(x\in V(Q)\cap B_i\). If one of its hubs
lies on \(Q\), it is consecutive to \(x\) on \(Q\). The other cycle
neighbor of \(x\) cannot be in \(B_i\), since it would form a triangle
with \(x\) and that hub. Thus \(x\) is marked. If neither hub lies
on \(Q\), consider the maximal consecutive block of \(B_i\) containing
\(x\) along \(Q\). The block cannot be all of \(Q\), since \(G[B_i]\)
is a forest. At an end of the block, the next vertex outside \(B_i\)
cannot be a hub. That end is therefore marked, and the block gives
a path of length less than \(2k\) from \(x\) to the mark in \(G[B_i]\).

\emph{Counting alternate edges.}
Label the positions of \(Q\) cyclically and pair them using alternate
cycle edges. Each connector is paired with a hub, so precisely \(r\)
pairs meet connectors. Each such pair has at most \(2|E(G)|=O(n)\)
ordered choices. Every remaining pair is an ordered edge of \(G[X]\)
and hence has \(O_k(s+1)\) choices by planarity. There are boundedly
many choices for the connector positions, and the pairs specify the
whole cycle. For each fixed \(r\) this gives at most
\[
                       O_k\bigl(n^r(s+1)^{k-r}\bigr)
\]
cycles. Summing using~\eqref{eq:r} and \(s+1\le n\) gives the first
bound. For \(s=0\), \eqref{eq:r-sharp} gives the second. The last
assertion follows from Lemmas~\ref{lem:one} and~\ref{lem:forest}.
\end{proof}

\section{Sharp stability}\label{sec:stability}

\begin{proof}[Proof of Theorem~\ref{thm:stability}]
Put \(N=n-k\) and \(x=N/k\). Since the differences \(a_i-x\) sum
to zero and have absolute value less than one, the linear terms in
the product expansion cancel, giving
\begin{equation}\label{eq:balanced}
                        M=x^k+O_k(n^{k-2}).
\end{equation}
Consider any sequence of graphs satisfying the hypothesis with
\(n\to\infty\). We have \(I(G)\ge (A-o(1))n^k\), so we may choose
\(H\) as in Lemma~\ref{lem:hubs}. In particular \(s=o(n)\), and
all classes are eventually nonempty. Proposition~\ref{prop:count}
and the arithmetic--geometric mean inequality give
\begin{equation}\label{eq:deficit}
 I(G)\le \prod_{i=1}^k b_i+R
      \le \left(\frac{N-s}{k}\right)^k
             +O_k\bigl(n^{k-2}(s+1)^2\bigr).
\end{equation}

On any subsequence with \(s\ge 1\), the error in~\eqref{eq:deficit}
is \(o(sn^{k-1})\), since \((s+1)^2/(sn)\le 4s/n=o(1)\).
By the mean value theorem and \(s=o(n)\),
\[
 x^k-\left(\frac{N-s}{k}\right)^k
              =\bigl(k^{1-k}+o(1)\bigr)s n^{k-1}.
\]
It follows from~\eqref{eq:balanced} and~\eqref{eq:deficit} that
\[
             M-I(G)\ge \bigl(k^{1-k}-o(1)\bigr)s n^{k-1},
\]
contradicting \(c<k^{1-k}\). Thus \(s=0\) eventually.

We now have \(P=\prod_i b_i\ge x^k-O_k(n^{k-1})\) by the hypothesis,
\eqref{eq:balanced} and Proposition~\ref{prop:count}. Put
\(z_i=(b_i-x)/x\). Then \(\sum_i z_i=0\), and by Lemma~\ref{lem:hubs}
we eventually have \(|z_i|\le 1/2\) for every \(i\). On this interval
the second derivative of \(\log(1+z)\) is at most \(-4/9\).
Consequently \(\log(1+z)\le z-2z^2/9\), and
\[
        \frac{2}{9}\sum_i z_i^2
        \le \log\left(\frac{x^k}{P}\right)=O_k(1/n).
\]
Hence \(|b_i-x|=O_k(\sqrt n)\). The implied constant depends only
on \(k\), since we may use \(c\le k^{1-k}\) in the bound on \(P\).
Arbitrarily large counterexamples would give a sequence contradicting
these conclusions.

For sharpness, take an alternating blow-up with class sizes
\(a_1,\ldots,a_{k-1},a_k-1\) and add one isolated vertex. All classes
are nonempty for large \(n\), and the drawing of
Section~\ref{sec:construction} gives planarity. By Lemma~\ref{lem:one}
applied before adding the isolated vertex, the deficit is
\[
             M-I(G)=\prod_{i=1}^{k-1}a_i
                 \le a_k^{k-1}< (n/k)^{k-1},
\]
where \(a_k=\lceil(n-k)/k\rceil<n/k\). The isolated vertex cannot
belong to any class and cannot serve as a hub with both adjacent
classes nonempty. The asserted size bounds force every class to be
nonempty for large \(n\). This proves failure at the endpoint.
\end{proof}

\section{The exact gap}\label{sec:gap}

The same product \(D\) that measures the loss in the construction
of Section~\ref{sec:construction} also bounds the loss from unbalancing
the class sizes.

\begin{lemma}\label{lem:integer}
Let \(b_1,\ldots,b_k\) be positive integers summing to \(n-k\).
Then \(P=\prod_i b_i\le M\), with equality exactly for the balanced
multiset. Otherwise \(P\le M-D\).
\end{lemma}

\begin{proof}
Whenever two entries \(p,q\) satisfy \(q-p\ge 2\), replace them by
\(p+1,q-1\). This increases the product by \(q-p-1\) times the
product of the unchanged entries. The sum of squares strictly
decreases, so the process terminates at the balanced multiset.
If any step was needed, the unchanged entries at the last step are
\(k-2\) members of that multiset. Their product is at least \(D\),
so the final increase alone is at least \(D\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
Section~\ref{sec:construction} gives planar graphs attaining both
values. Let \(G\) be any planar graph of order \(n\) with
\(I(G)\ge M-D\). Since \(D=O_k(n^{k-2})\), for large \(n\) we may
apply Theorem~\ref{thm:stability} with \(c=k^{1-k}/2\). We obtain
independent hubs with \(s=0\) and \(b_i=n/k+O_k(\sqrt n)\).
There are \(P=\prod_i b_i\) transversals, and \(P\le M\) by
Lemma~\ref{lem:integer}.

For each interclass edge \(e\) between \(B_i\) and \(B_j\), let
\(\mathcal T_e\) be the family of transversals containing both
endpoints of \(e\). Each has \(e\) as a chord, and
\[
        |\mathcal T_e|=\prod_{\ell\notin\{i,j\}} b_\ell
                    =(1+o(1))D
\]
uniformly in \(i,j\), since \(D\sim(n/k)^{k-2}\).
If \(e,f\) are distinct interclass edges, their endpoints either
require two different vertices from the same class or prescribe
vertices in at least three classes. Indeed, the graph is simple,
so the two edges have at least three distinct endpoints. Thus
\(\lvert\mathcal T_e\cap\mathcal T_f\rvert\le n^{k-3}\).
By Proposition~\ref{prop:count}, the existence of two such edges
would give
\begin{align*}
 I(G)&\le P-|\mathcal T_e\cup\mathcal T_f|+R\\
     &\le M-(2+o(1))D+O_k(n^{k-3})\\
     &< M-D
\end{align*}
for all sufficiently large \(n\), a contradiction.

With at most one interclass edge we have \(R=0\). If there is no
such edge then \(I(G)=P\), so Lemma~\ref{lem:integer} gives \(M\)
for balanced sizes and at most \(M-D\) otherwise. If there is just
one edge between \(B_i\) and \(B_j\), then Lemma~\ref{lem:one} gives
\[
                 I(G)=P-\prod_{\ell\notin\{i,j\}}b_\ell.
\]
For \(P<M\), the first term is at most \(M-D\) and the subtracted
product is positive. For \(P=M\), the subtracted product is at least
\(D\). Hence the only value above \(M-D\) is \(M\), and attaining it
requires balanced sizes and no interclass edge. Since \(s=0\),
independence of the hubs and Lemma~\ref{lem:forest} now give exactly
the stated family of maximizers.
\end{proof}

The second value can also arise without an interclass edge. For
example, if \(a_{k-1}=a_k=t\ge 2\), replacing these two sizes by
\(t-1,t+1\) in an alternating blow-up decreases the count by
\(\bigl(t^2-(t-1)(t+1)\bigr)D=D\).

\bibliographystyle{plain}
\bibliography{refs}

\end{document}